\documentclass[11pt,reqno]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amssymb,mathtools}
\usepackage[margin=1.17in,headheight=14pt]{geometry}
\usepackage{tikz}
\usepackage{microtype}
\usepackage[colorlinks,linkcolor=blue!45!black,citecolor=blue!45!black,urlcolor=blue!45!black]{hyperref}
\hypersetup{pdftitle={Linear Brunn-Minkowski stability with a simplex summand},pdfauthor={Mingchang Liu}}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}

\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}
\newtheorem{question}[theorem]{Question}
\numberwithin{equation}{section}
\newcommand{\R}{\mathbb R}
\newcommand{\E}{\mathbb E}
\newcommand{\Prb}{\mathbb P}
\newcommand{\ind}{\mathbf 1}
\newcommand{\Om}{\mathcal O}
\newcommand{\A}{\mathcal A}
\newcommand{\eps}{\varepsilon}
\newcommand{\dt}{\mathcal D}
\newcommand{\dif}{\mathbin{\triangle}}
\DeclareMathOperator{\TV}{TV}
\DeclareMathOperator{\law}{Law}
\DeclareMathOperator{\conv}{conv}
\newcommand{\arx}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}
\allowdisplaybreaks[1]
\begin{document}
\title[Linear stability with a simplex summand]{Linear Brunn--Minkowski stability\\ with a simplex summand}
\author{Mingchang Liu}
\email{mliu416@gatech.edu}
\date{}
\keywords{Brunn--Minkowski inequality, simplex, stability, dual total correlation}
\begin{abstract}
Let $K$ be a measurable set in $\R^d$ with the same positive volume as a simplex $\Delta$.
We bound the volume of the symmetric difference between $K$ and a suitable translate of $\Delta$ by
$C|\Delta|\log\bigl(|(K+\Delta)/2|^*/|\Delta|\bigr)$, where $C$ is absolute and the star denotes outer volume.
The linear dependence is sharp even for triangles.
We lift the midpoint problem to a product of exponential measures.
Above a prescribed height the lift records the sum with an orthant.
Below that height we fill in the orthant and estimate the error from the resulting gaps in the coordinate sections.
\end{abstract}
\maketitle

\section{Introduction}

How much can a set change shape without appreciably increasing its sum with a simplex?
For two arbitrary sets of equal volume, the Brunn--Minkowski inequality gives a lower bound for the volume of their midpoint set.
Even for rectangles in the plane, a change of shape of order $s$ can produce an excess of order $s^2$.
A simplex behaves differently.

For a full-dimensional simplex $\Delta\subset\R^d$ and a Lebesgue measurable set $K$ with $|K|=|\Delta|$, write
\[
 \A(K,\Delta)=\inf_{a\in\R^d}\frac{|K\dif(a+\Delta)|}{|\Delta|},
 \qquad
 L(t)=\log\frac{|tK+(1-t)\Delta|^*}{|\Delta|},\quad 0<t<1.
\]
Here $|\,\cdot\,|^*$ is Lebesgue outer measure. The sum is the ordinary set sum, so changing $K$ on a null set may change $L(t)$.
We use natural logarithms. The infimum in $\A$ is attained.
Indeed, the overlap is continuous by continuity of translations in $L^1$ and tends to zero at infinity since $K$ has finite measure.

\begin{theorem}\label{thm:main}
For every $d\ge1$, every full-dimensional simplex $\Delta\subset\R^d$ and every measurable $K$ of the same volume,
\begin{equation}\label{eq:main}
 \A(K,\Delta)\le C\log\frac{|(K+\Delta)/2|^*}{|\Delta|}
\end{equation}
with an absolute constant $C$.
\end{theorem}

In particular $K$ may be disconnected.
The logarithm in \eqref{eq:main} is taken before any $d$th root.
If one uses the logarithm of the ratio of volume radii, the right hand side acquires a factor $d$.
For $\Delta=\conv\{(0,0),(1,0),(0,1)\}$ and its image $K$ under $(x,y)\mapsto(x+sy,y)$, $0<s<1$, we will obtain
\[
 \A(K,\Delta)=\frac{2s}{2+s},\qquad L(1/2)=\log(1+s/2).
\]
Thus no function of smaller order than $L(1/2)$ can replace it in \eqref{eq:main}.

\subsection{Comparison with earlier results}
Figalli, van Hintum and Tiba \cite[Theorems 1.4 and 1.5]{FHT} proved sharp stability estimates for two measurable summands of equal volume.
At the midpoint and for a small relative excess $\delta$, the symmetric difference up to translation is $O_d(\sqrt\delta)$ times the common volume.
The estimate linear in $\delta$ in their Theorem 1.4 controls the volume missing from the individual convex hulls.
That quantity vanishes for two different convex bodies.
See also their transport argument \cite{FHTtransport}.
The distinction between the two estimates matters even for an arbitrarily small shear of a triangle.

For a fixed convex summand, Barchiesi and Julin \cite[Theorem 2 and Corollary 1]{BJ} bounded the squared asymmetry in terms of the volume excess, with a dimensional constant.
The dependence on dimension can vary with the summand.
For an open unit cube and a measurable set of volume one, Barchiesi \cite[Theorem 2]{Cube} bounded the squared asymmetry by $O(d^2)$ times the excess in volume radius at the midpoint.
For a ball he obtained an absolute constant for the squared asymmetry in terms of the relative volume excess \cite[Corollary 4.1]{Ball}.
In \eqref{eq:main} the simplex gives a linear bound on the asymmetry itself.

Eldan and Klartag \cite[Theorem 1.2]{EK} studied the quadratic Wasserstein distance between the uniform laws of two centered convex bodies, one of which is isotropic.
For two isotropic convex bodies Zhao \cite[Main Theorem]{Zhao} gives $W_2^2\le C\log R$, where $R$ is the midpoint volume divided by the geometric mean of the two volumes.
Separate isotropic normalizations of the summands would in general change their sum.

There is a precedent for a linear estimate at a polytope in anisotropic isoperimetry.
The quantitative Wulff inequality of Figalli, Maggi and Pratelli \cite[Theorem 1.1]{FMP} controls the squared asymmetry of a finite-perimeter set relative to the Wulff shape, with a constant depending only on dimension.
For a crystalline surface tension, Figalli and Zhang \cite[Theorem 1.4 in the preprint]{FZ} obtained a local linear estimate at equal volume relative to a family of polytopes with the same outward unit facet normals.
In the case of a simplex all such polytopes of the same volume are translates.
Their constants depend on the dimension and the crystal.
We discuss the resulting fixed-dimensional estimate in Section~\ref{sec:end}.
In the finitely many small dimensions we prove Theorem~\ref{thm:main} by compactness, the classical equality case of Brunn--Minkowski and facet sections.

\subsection{Why exponential measures enter}
Set $n=d+1$. In barycentric coordinates we may take
\[
 H=\{x\in\R^n:T(x)=n\},\qquad T(x)=\sum_{i=1}^n x_i,\qquad
 \Delta=H\cap\Om,\qquad \Om=[0,\infty)^n .
\]
A section of $K+\Om$ at height $r\ge n$, scaled back to $H$, is exactly
\begin{equation}\label{eq:basic}
 \frac nr K+\left(1-\frac nr\right)\Delta .
\end{equation}
We use $d\nu(x)=e^{-T(x)}\,dx$ on all of $\R^n$, since points of $K$ may have negative coordinates.
The restriction of $\nu$ to $\Om$ is a product probability.
Its height has mean $n$ and standard deviation $\sqrt n$.
The expression in \eqref{eq:basic} therefore suggests dilating the upper set $K+\Om$ until typical heights see an interpolation with both coefficients bounded away from zero.

For compact $K$ each coordinate section through a point of the dilated upper set is a ray.
The product of the rays is a translated orthant, whose sections at fixed height are simplices.
Thus an approximation by a product measure can supply the comparison simplex.

Two difficulties arise. First, an approximation at an intermediate height must give one for $K$ itself.
If a point of $K$ is beyond several faces of a comparison simplex, we assign it to just one face.
We choose the assignment so that each face receives enough points from $\Delta$ to keep a comparable volume outside after interpolation.
This gives a dimension-independent estimate in the reverse direction to Minkowski addition.

Second, $K+\Om$ has no mass below height $n$.
Even when $K=\Delta$, this omission would leave a positive error at every fixed dilation.
We put back precisely the part of $\Om$ below that height.
The price is that a coordinate section can now have a gap.
Every such gap identifies a point of $\Delta$ missing from $K$.
After a suitable dilation the total error is exponentially small in $n$ \emph{times the missing fraction}.
This factor allows us to treat arbitrarily small deficits.

We first show how to approximate a conditioned product measure by using the coordinate sections through a single random point.
Section~\ref{sec:match} gives the geometric estimate for interpolation.
The exponentially weighted orthant problem in Section~\ref{sec:weight} illustrates how these arguments fit together before the issue of gaps arises.
Sections~\ref{sec:lift} and \ref{sec:fixed} prove Theorem~\ref{thm:main}.
The last sections treat interpolation, mixed volumes, sharpness and the behavior at the endpoint $t=1$.

Throughout, $C,c$ denote positive absolute constants which may change from line to line. Dependence on the dimension is indicated by a subscript.

\section{Coordinate sections through a random point}\label{sec:product}

Let $P=\bigotimes_{i=1}^n P_i$ be a product of $\sigma$-finite measures on standard Borel spaces.
For a measurable $A$ with $0<P(A)<\infty$, write $\mu=P(\,\cdot\mid A)$.
For $a\in A$ let $A_i(a)$ be the section obtained by varying coordinate $i$ alone and put
\[
 F_i(a)=P_i(\,\cdot\mid A_i(a)).
\]
For $\mu$-almost every $a$ all section masses are positive and finite.
Indeed, the density of the complementary marginal with respect to $\bigotimes_{j\ne i}P_j$ is $P_i(A_i(a))/P(A)$ by Fubini.
For such $a$ the product of these laws is $P$ conditioned on the rectangle $\prod_i A_i(a)$.
The same point $a$ determines all the sides.
On the exceptional null set choose arbitrary fixed laws.

For probability measures we use $\TV(\lambda,\rho)=\sup_B|\lambda(B)-\rho(B)|$.
If $U,V$ have positive finite measure under $P$, integration of the smaller of their normalized densities gives
\begin{equation}\label{eq:TV}
 \TV(P(\,\cdot\mid U),P(\,\cdot\mid V))
 =1-\frac{P(U\cap V)}{\max(P(U),P(V))}.
\end{equation}
In particular, if this distance is at most $\theta<1/2$ and $P(U)=1+O(\theta)$, then
\begin{equation}\label{eq:mass}
 P(U\dif V)=O(\theta),\qquad P(V)=1+O(\theta).
\end{equation}
Indeed, the smaller mass is at least $1-\theta$ times the larger one.

For $X$ of law $\mu$, denote by $X_{<i}$ and $X_{>i}$ the coordinates before and after $i$.
We use the dual total correlation in the form
\begin{equation}\label{eq:dtc}
 \dt(X)=\sum_{i=1}^n I(X_i;X_{>i}\mid X_{<i}).
\end{equation}
For densities $p,q$ relative to a common measure, write
$D(p\Vert q)=\int p\log(p/q)$ for relative entropy, with value $+\infty$ if the first law is not absolutely continuous with respect to the second.
Their Hellinger affinity is $\int\sqrt{pq}$.
The mutual information $I(U;V)$ is the relative entropy of the joint law with respect to the product of its marginals.
Conditional mutual information averages the corresponding relative entropy under the conditional laws.
This definition permits infinite values and requires no individual differential entropies.
Dual total correlation goes back to Han \cite{Han}.
For \eqref{eq:dtc} on general spaces see Austin \cite[Lemma 4.3(b) in the preprint]{Austin}.

\begin{theorem}\label{thm:product}
For a product measure conditioned on $A$ as above,
\begin{equation}\label{eq:product}
 \E_{a\sim\mu}\TV\left(\mu,\bigotimes_{i=1}^n F_i(a)\right)
 \le 4\dt(X).
\end{equation}
\end{theorem}

For counting measure on a finite product, $\mu$ is uniform on $A$.
Writing $\pi_{-i}$ for deletion of coordinate $i$, we have
\[
 \dt(X)\le\sum_i\log|\pi_{-i} A|-(n-1)\log|A|.
\]
This follows from the entropy formula below and the upper bound for entropy by the logarithm of support size.
For stability of the discrete Loomis--Whitney and uniform cover inequalities see Ellis, Friedgut, Kindler and Yehudayoff \cite{EFKY} and Koide \cite[Corollary 11.1]{Koide}.
For a general law on finite alphabets Koide \cite[Theorem 10.1]{Koide} also obtains squared Hellinger distance $O(\dt(X))$ to some product law.
Indeed for $n\ge2$, take the $n$ coordinate deletions with weights $1/(n-1)$ and no Euclidean part.
The separation is $1/(n-1)$ and the entropy deficit is $\dt(X)/(n-1)$.
Here we need the mean total variation for the product of the \emph{sampled sections}.
The control of gaps in Section~\ref{sec:lift} uses their actual distribution.

\begin{proof}[Proof of Theorem~\ref{thm:product}]
We replace one coordinate at a time by its section law through the sampled point, retaining the conditional distribution of the remaining block.
Fix almost any realization of $X_{<i}$.
Under this conditioning write $\lambda$ for the joint law of the next coordinate $x$ and the remaining block $y$, with marginals $m$ and $q$.
Write $f_y$ for the conditional law of $x$ given $y$, and $k_x$ for the conditional law of $y$ given $x$.
In particular $f_y$ is the normalized restriction of $P_i$ to the corresponding coordinate section.

Let $y,z$ be independent of law $q$ and set $J=\E\,\TV(f_y,f_z)$.
For a pair $(x,y)$ drawn from $\lambda$,
\begin{align*}
 \E_\lambda\TV(\lambda,f_y\otimes k_x)
 &\le \E_y\TV(\lambda,f_y\otimes q)+\E_x\TV(q,k_x)\\
 &= J+\TV(\lambda,m\otimes q)\\
 &= J+\E_y\TV(f_y,m)\le2J.
\end{align*}
In the first equality, disintegrate the two probabilities in the first term over their common second marginal.
The last inequality uses $m=\E_z f_z$.

For the normalized restrictions to $U,V$ of masses $0<a\le b<\infty$ under $P_i$, their affinity is $r=P_i(U\cap V)/\sqrt{ab}$. Write $s=\sqrt{a/b}$.
Then $r\le s\le1$.
By \eqref{eq:TV} their distance is $1-rs\le1-r^2\le2(1-r)$.
Set $u_y=\sqrt{df_y/dP_i}$ and $w=\sqrt{dm/dP_i}$.
The variance identity in $L^2(P_i)$ gives
\[
 J\le \E_{y,z}\|u_y-u_z\|_2^2
 =2\E_y\|u_y-\E_z u_z\|_2^2
 \le2\E_y\|u_y-w\|_2^2\le2 I_\lambda(x;y).
\]
Indeed Jensen's inequality gives
\[
 D(p\Vert q)=-2\int p\log\sqrt{q/p}
 \ge -2\log\int\sqrt{pq}\ge\int(\sqrt p-\sqrt q)^2 .
\]
Apply this to $f_y,m$ and use $\E_y D(f_y\Vert m)=I_\lambda(x;y)$.

Now draw $a$ once from $\mu$. Freeze the first $i$ section laws at this same point and keep the true conditional law of the remaining coordinates.
For $0\le i\le n$ define
\begin{equation}\label{eq:chain}
 Q_i(a)=\left(\bigotimes_{j=1}^i F_j(a)\right)
   \otimes\law(X_{>i}\mid X_{\le i}=a_{\le i}).
\end{equation}
The common first $i-1$ factors cancel for each fixed $a$ in the distance between $Q_{i-1}(a)$ and $Q_i(a)$, even though these factors depend on later coordinates.
Given the prefix of $a$, what remains is precisely $\TV(\lambda,f_y\otimes k_x)$ with $(x,y)$ of law $\lambda$.
Taking expectations and summing the triangle inequality from $Q_0=\mu$ to $Q_n$ proves \eqref{eq:product}.
\end{proof}

\subsection{A dilation identity}
When the entropies are finite, the chain rule gives
\begin{equation}\label{eq:entropy}
 \dt(X)=h(X)-\sum_i h(X_i\mid X_{-i}),
\end{equation}
where $X_{-i}$ omits just $X_i$.
Indeed the $i$th summand in \eqref{eq:dtc} is
$h(X_i\mid X_{<i})-h(X_i\mid X_{-i})$.
We use differential entropy $h=-\int p\log p$ for densities $p$ and its discrete analogue for counting measure.

Take $d\nu=e^{-T(x)}dx$ on $\R^n$.
Suppose $A$ has positive volume and each coordinate on $A$ is bounded below.
For $s>0$ let $X$ have law $\nu(\,\cdot\mid sA)$ and set $g(s)=\log\nu(sA)$.
Then
\begin{equation}\label{eq:dilate}
 h(X)=g(s)+\E T(X)=n+g(s)-sg'(s).
\end{equation}
In fact $\nu(sA)=s^n\int_A e^{-sT(x)}\,dx$.
The coordinate lower bounds give exponential integrability at nearby parameters and justify differentiation.
Each marginal density is bounded by a constant times a product of exponentials on a translated orthant.
This gives finite entropy, using $|z\log z|\le C\sqrt z$ for $0\le z\le1$ and boundedness for the part above one.

If $A+\Om=A$, almost every conditional coordinate law is a translated unit exponential, of entropy one.
In this case
\begin{equation}\label{eq:upper}
 0\le\dt(X)=g(s)-sg'(s)=-s^2\frac{d}{ds}\frac{g(s)}s.
\end{equation}
For a general $A$ the difference between \eqref{eq:upper} and \eqref{eq:entropy} is exactly the sum of the conditional entropy corrections.

\section{Matching points across the facets}\label{sec:match}

We need to recover a set from one of its sums with a simplex.
The same argument works for the exponential measure on the orthant.
In either case the comparison sets are given by lower bounds on individual coordinates.
We first match points facet by facet. At the end of this section we also derive the estimate by the union argument of Barchiesi and Julin \cite[proof of Lemma 4]{BJ}, in the volume-radius form used by Barchiesi \cite[Lemma 7]{Cube}.

\subsection{Two measures}
Use one of the following two choices of space $V$, measure $\mu$ and sets $S_b$, where $b\in\R^n$.
\begin{itemize}
\item In $V=H=\{T=n\}$ with $n\ge2$, let $\mu$ be relative volume normalized by $\mu(\Delta)=1$, and let $S_b=H\cap(b+\Om)$.
\item In $V=\R^n$ let $\mu=\nu$, where $d\nu=e^{-T(x)}dx$, and let $S_b=b+\Om$.
\end{itemize}
In both cases put $S=S_0$. We have
\begin{equation}\label{eq:shell}
 \mu(S_b)=\Phi(T(b)),\qquad
 \Phi(v)=
 \begin{cases}
 (1-v/n)_+^{n-1}&\text{on }H,\\
 e^{-v}&\text{on }\R^n .
 \end{cases}
\end{equation}
In the first case subtract $b$ and rescale the simplex.
On $[-2,2]$ the two functions are Lipschitz with a common absolute bound.
In particular, lowering several thresholds by amounts with a small sum creates only a thin layer, regardless of how many thresholds move.

For compact $A,B\subset V$ we have
\begin{equation}\label{eq:mult}
 \mu(uA+(1-u)B)\ge\mu(A)^u\mu(B)^{1-u},\qquad 0<u<1.
\end{equation}
On $H$ this follows from Brunn--Minkowski and the arithmetic--geometric mean inequality.
In $\R^n$ it follows from Pr\'ekopa--Leindler \cite[Theorem 7.1]{Gardner} applied with the log-affine density $e^{-T}$.
We will apply \eqref{eq:mult} to sums contained in disjoint measurable regions.
One can take compact subsets of the two summands and let their masses increase to the indicated masses.

\begin{lemma}\label{lem:match}
In either setting let $E\subset V$ be a measurable set of $\mu$-mass one.
If $1/2\le u<1$ and $|T(b)|\le1$, then
\begin{equation}\label{eq:pull}
 \mu(E\setminus S_b)
 \le C\,\mu^*\bigl((uE+(1-u)S)\setminus S_{ub}\bigr).
\end{equation}
Consequently, for some $b'$ with $T(b')=0$,
\[
 \mu(E\dif S_{b'})\le
 C\left(\mu^*\bigl((uE+(1-u)S)\setminus S_{ub}\bigr)+|T(b)|\right).
\]
\end{lemma}

\begin{proof}
Write $D=E\setminus S_b$ and $\beta=\mu(D)$.
Suppose first that $\beta>0$.
For $x\in D$, let
\[
 d_i(x)=(b_i-x_i)_+,\qquad d_*(x)=\max_i d_i(x).
\]
Retain the indices $i$ for which $d_i$ is positive on a set of positive measure.
Remove the null set on which any discarded $d_i$ is positive.
We will use the same weights both to allocate a supply of partners in $S$ and to recover the chosen face from the image.

\smallskip
\noindent\emph{Balancing the faces.}
Choose positive $p_i$ on the retained indices, of sum one, so that
\begin{equation}\label{eq:balance}
 \mu\left\{x\in D:\ \frac{d_i(x)}{p_i}=
             \max_j\frac{d_j(x)}{p_j}\right\}=\beta p_i .
\end{equation}
All extrema over indices below refer to retained indices.
To see that such weights exist, let $\mathbb E_D$ denote integration against the probability $\mu|_D/\beta$ and minimize
\[
 G(v)=\log\sum_i e^{v_i}
     +\E_D\max_i\left(\log\frac{d_i(x)}{d_*(x)}-v_i\right),
 \qquad \log 0=-\infty .
\]
Division by $d_*$ makes the maximum lie between $-\max v_i$ and $-\min v_i$.
Thus no logarithmic moment assumption on $E$ is needed.
The function is continuous and unchanged by adding a constant to all entries.
Normalize $\max v_i=0$. If $v_i\to-\infty$, then the second term tends to infinity, since its integrand is nonnegative everywhere and $d_i/d_*$ exceeds some positive number on a set of positive measure.
A minimum exists.
Ties for the largest positive ratio lie on proper affine hyperplanes, also in the case $V=H$.
Differentiating at the minimum, justified by the Lipschitz bound for the maximum, gives \eqref{eq:balance} with $p_i=e^{v_i}/\sum_j e^{v_j}$.

\smallskip
\noindent\emph{Keeping a definite distance from each face.}
Set $p_i=0$ on discarded indices and fix $\kappa=c_0\beta$ for a small absolute $c_0>0$.
Delete those $x\in D$ with $\max_j d_j(x)/p_j\le\kappa$.
All deleted points lie in
\[
 S_{b-\kappa p}\setminus S_b.
\]
By \eqref{eq:shell} their total mass is at most $C\kappa\le\beta/2$.
Let $D_i$ be the remaining points assigned to $i$ by \eqref{eq:balance}, with ties omitted. Then
\begin{equation}\label{eq:kept}
 \sum_i\mu(D_i)\ge\beta/2,\qquad \mu(D_i)\le\beta p_i.
\end{equation}

\smallskip
\noindent\emph{Choosing points of $S$.}
Pair $D_i$ with the set $B_i$ of $y\in S$ for which $y_i/p_i$ is the unique minimum of $y_j/p_j$ and is less than $\kappa/2$.
We claim that
\[
 \mu(B_i)=p_i\bigl(1-\Phi(\kappa/2)\bigr)\ge c\beta p_i .
\]
Indeed, take independent unit exponentials $Y_1,\ldots,Y_n$.
The joint density that the minimum of $Y_j/p_j$ occurs at time $r$ with index $i$ is $p_i e^{-r}$.
Conditional on the time and index, the sum of the $Y_j$ is $r$ plus the sum of $n-1$ independent unit exponentials, by lack of memory. The coordinates with $p_j=0$ are untouched.
Thus the index is independent of the pair consisting of the time and the sum.
This gives the claim for the orthant and, on replacing $Y$ by $nY/T(Y)$, for the simplex.
The latter vector is uniform on $\Delta$ by a change of variables.
In both cases the minimum exceeds $z\ge0$ with probability $\mu(S_{zp})=\Phi(z)$.
The lower bound follows from \eqref{eq:shell} and $(n-1)/n\ge1/2$ in the simplex case.

\smallskip
\noindent\emph{Disjoint images.}
If $x\in D_i$, $y\in B_i$ and $z=ux+(1-u)y$, then
\[
 \frac{z_i-ub_i}{p_i}<-u\kappa+(1-u)\kappa/2<0 .
\]
Moreover $i$ uniquely minimizes $(z_j-ub_j)/p_j$ because it minimizes both $(x_j-b_j)/p_j$ and $y_j/p_j$.
Hence different indices give disjoint regions outside $S_{ub}$.
By \eqref{eq:mult} and \eqref{eq:kept}, their combined mass is at least
\[
 \sum_i\mu(D_i)^u\mu(B_i)^{1-u}
 \ge c\sum_i\mu(D_i)\ge c\beta/2 .
\]
This proves \eqref{eq:pull}, which is immediate if $\beta=0$.

Finally change one entry of $b$ by $-T(b)$ to get $b'$.
The two sets are nested and their masses differ by at most $C|T(b)|$.
Since $E$ and $S_{b'}$ have equal mass, the second assertion follows.
\end{proof}

The deletion step uses the fact that a deleted point satisfies \emph{every} coordinate bound with slack $\kappa p_j$.
Thus a single difference of volumes in \eqref{eq:shell} bounds the total mass deleted.

\subsection{Comparison by a union}
Here is the shorter volume argument for \eqref{eq:pull}, including its extension to the exponential measure.
Set $m=\mu(S_b)$, $\beta=\mu(E\setminus S_b)$ and $D=E\cup S_b$.
For $d=n-1$ in the simplex case put
\[
 G(x)=
 \begin{cases}
 (1-u+ux^{1/d})^d &\text{on }H,\\
 x^u &\text{on }\R^n .
 \end{cases}
\]
In both cases $uS_b+(1-u)S=S_{ub}$ and $G(m)=\mu(S_{ub})$.
For $H$ this follows by writing $S_b=b+(1-T(b)/n)\Delta$.
Consequently
\begin{align*}
 \mu^*((uE+(1-u)S)\setminus S_{ub})
 &=\mu^*(uD+(1-u)S)-G(m)\\
 &\ge G(m+\beta)-G(m).
\end{align*}
The equality uses measurability of $S_{ub}$, and the inequality follows by compact approximation from Brunn--Minkowski on $H$ or Pr\'ekopa--Leindler on $\R^n$.
On $H$ the derivative is $u(u+(1-u)x^{-1/d})^{d-1}$, and on $\R^n$ it is $ux^{u-1}$.
Both are at least $u/\max(1,x)$.
As $0<m\le m+\beta\le e+1$ and $u\ge1/2$, the last difference is at least $\beta/(2(e+1))$.

\section{An exponentially weighted orthant}\label{sec:weight}

The measure $d\nu=e^{-T(x)}\,dx$ on $\R^n$ is infinite but $\nu(\Om)=1$.
A translate $b+\Om$ has mass one precisely when $T(b)=0$.

\begin{theorem}\label{thm:weight}
Let $B\subset\R^n$ be convex and $\nu(B)=1$. Then
\[
 \min_{T(b)=0}\nu(B\dif(b+\Om))
 \le C\log\nu\bigl((B+\Om)/2\bigr)
\]
with an absolute constant.
\end{theorem}

\begin{proof}
Assume first that $B$ is compact.
Let $U=B+\Om$ and $g(s)=\log\nu(sU)$ for $s>0$.
All coordinates on $U$ are bounded below, and $U$ is an upper set.
Write $D(s)$ for the dual total correlation of the law conditioned on $sU$.
Integrating \eqref{eq:upper} gives
\[
 \int_{1/2}^1 \frac{D(s)}{s^2}\,ds
 = 2g(1/2)-g(1)\le 2g(1/2),
\]
since $U$ contains $B$.
Also $g(s)/s$ is nonincreasing, so $0\le g(s)\le 2s g(1/2)$ for $1/2\le s\le1$.
Thus, writing $\eps=g(1/2)$, we can choose $1/2<s<1$ with $D(s)\le2\eps$.

Take $\eps$ small, as the left side of the theorem is at most two.
The coordinate sections of $sU$ through a point sampled from $\nu(\,\cdot\mid sU)$ are rays.
Theorem~\ref{thm:product} gives a choice whose product is a translate $a+\Om$ with normalized measure within $C\eps$ of that on $sU$ in total variation.
By \eqref{eq:mass},
\[
 \nu(sU\dif(a+\Om))\le C\eps,\qquad |T(a)|\le C\eps ,
\]
where the latter inequality uses $\nu(a+\Om)=e^{-T(a)}$.
Since $sU=sB+(1-s)\Om$, Lemma~\ref{lem:match} with $u=s$ and threshold $a/s$ proves the claim for compact $B$.

In general $B+\Om$ is measurable.
Indeed for any upper set, $x+r\ind$ lies in the interior whenever $x$ lies in the closure and $r>0$, where $\ind$ is the vector of ones.
Its boundary meets every line in direction $\ind$ at most once and is null by Fubini.
We can suppose the midpoint mass is finite and write $\eps$ for its logarithm.
Choose compact convex subsets $K_j\subset B$ with masses $m_j\uparrow1$, by taking convex hulls of compact approximants.
With $h_j=(\log m_j)e_1$ we have $\nu(K_j+h_j)=1$, and
\[
 \log\nu\bigl((K_j+h_j+\Om)/2\bigr)
 \le \eps-\tfrac12\log m_j.
\]
If $b_j+\Om$ is the unit mass translate supplied by the compact case, then $b_j-h_j+\Om$ is a subset of it of mass $m_j$.
Translating back gives
\[
 \nu(B\dif(b_j+\Om))\le 2(1-m_j)+Cm_j(\eps-\tfrac12\log m_j).
\]
Pass to the limit.
On $T(b)=0$ the overlap with $B$ is continuous by dominated convergence and tends to zero at infinity because $\max_i b_i\to\infty$ there.
The minimum is therefore attained.
\end{proof}

By a linear change of variables the same conclusion holds for a full-dimensional simplicial cone with density proportional to $e^{-\ell(x)}$, where the linear form $\ell$ is strictly positive on its nonzero rays.
Choose the generators to have height one under $\ell$ and normalize the measure to give the cone mass one.
The coordinates in that basis give precisely the preceding theorem.

\section{The simplex in large dimension}\label{sec:lift}

We prove Theorem~\ref{thm:main} first for compact $K$ in all sufficiently large dimensions.
As in the introduction, use the simplex $\Delta=H\cap\Om$ with $n=d+1$.
Write $|\,\cdot\,|$ for the normalized volume on $H$.
Translate $K$ in $H$ to maximize its overlap with $\Delta$ and put
\[
 \alpha=|\Delta\setminus K|=|K\setminus\Delta|=\tfrac12\A(K,\Delta),
 \qquad \eps=L(1/2).
\]
The maximum exists by continuity of the overlap and compactness.
It suffices to take $\eps$ smaller than a fixed positive constant.

\subsection{The excess far above the simplex}
For $0<v\le1$ put $f(v)=|vK+(1-v)\Delta|$.
Then $f(v)\ge1$ and
\begin{equation}\label{eq:good}
 f(v)\le e^{2v\eps}\quad(1/2\le v\le1).
\end{equation}
Indeed, the midpoint set is the sum of $vK+(1-v)\Delta$ and $\Delta$ with weights $1/(2v)$ and $1-1/(2v)$, so \eqref{eq:mult} applies.
For $v<1/2$ we need a bound on the \emph{excess} $f(v)-1$.
An estimate on $f(v)$ alone would leave a positive error even for $K=\Delta$.

\begin{lemma}\label{lem:exterior}
For $0<v<1/2$,
\[
 f(v)-1\le[2(1-v)]^d(\alpha+e^\eps-1).
\]
\end{lemma}

\begin{proof}
Identify $H$ affinely with $\R^d$, taking the origin in the interior of $\Delta$.
We claim that for $R\ge1$,
\begin{equation}\label{eq:ext}
 |(K+R\Delta)\setminus(1+R)\Delta|
 \le R^d |(K+\Delta)\setminus 2\Delta| .
\end{equation}
For the classical Kneser inequality and a contraction by ordered Dirichlet cells for a centrally symmetric body see Stach\'o \cite[\S2 and Theorem 4]{Stacho}.
Here we must account for the asymmetry of the simplex gauge and keep the contracted points exterior to the smaller simplex.

First take a finite set of centers $F$ in place of $K$.
Write $\rho$ for the gauge of $\Delta$, so that $\rho(y)\le r$ means $y\in r\Delta$ for $r\ge0$.
Assign $z$ to a center $k$ minimizing $\rho(z-k)$, using a fixed order to break ties.
For $z\in F+R\Delta$ the point $w=k+(z-k)/R$ belongs to $F+\Delta$ and is assigned to the same center.
Indeed, for every center $k'$,
\[
 \rho(w-k')\ge\rho(z-k')-\rho(z-w)
 \ge \rho(z-k)/R=\rho(w-k),
\]
and any strict comparison at $z$ remains strict.
This argument uses the gauge in just one direction.

If $z$ is outside $(1+R)\Delta$, some facet inequality $\ell\le1$ of $\Delta$ has $\ell(z)>1+R$.
Since $\ell(z-k)\le R$ we have $\ell(k)>1$, whence
$\ell(w)=(1-1/R)\ell(k)+\ell(z)/R>2$.
Thus the map into the smaller exterior set is injective and has Jacobian $R^{-d}$ on each cell.
This proves \eqref{eq:ext} for finite sets.
For $h>0$ take a finite $F\subset K$ with $K\subset F+h\Delta$.
Use the finite estimate at $R+h$ on the part of $K+R\Delta$ outside $(1+R+h)\Delta$, bound $F+\Delta$ by $K+\Delta$, and let $h$ decrease to zero.

Finally $(K+\Delta)\cap2\Delta$ contains $2(K\cap\Delta)$.
The exterior volume on the right of \eqref{eq:ext} before multiplication by $R^d$ is therefore at most $2^d(e^\eps-1+\alpha)$.
Use $R=(1-v)/v$ and dilate by $v$ to finish.
\end{proof}

\subsection{Filling the lower part of the orthant}
Define a set in $\R^n$ by
\begin{equation}\label{eq:splice}
 A=\bigl(\Om\cap\{T<n\}\bigr)\ \cup\ (K+\Om).
\end{equation}
All its coordinates are bounded below.
At height $n$ its section is exactly $K$.
Below $n$ we have filled in the entire section of $\Om$.
Figure~\ref{fig:splice} shows the resulting interruption of a coordinate section.

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[x=2.12cm,y=2.12cm,>=stealth,font=\small,
   fiber/.style={line width=1.35pt,blue!45!black},
   point/.style={circle,inner sep=0pt,minimum size=4.4pt,
                 fill=blue!45!black,draw=blue!45!black},
   cut/.style={point,fill=white},
   guide/.style={black!60,densely dashed,thin}]
\fill[black!9] (0,0)--(0,2)--(2,0)--cycle;
\fill[blue!27!black!38] (-.30,2.30)--(-.30,2.58)--(2.62,2.58)
 --(2.62,-.20)--(2.20,-.20)--(1.25,.75)--(1.25,1.25)--(.75,1.25)--cycle;
\draw[thin] (-.30,2.58)--(-.30,2.30)--(.75,1.25)--(1.25,1.25)
 --(1.25,.75)--(2.20,-.20)--(2.62,-.20);
\draw[->] (-.48,0)--(2.82,0) node[right] {$x_1$};
\draw[->] (0,-.38)--(0,2.75) node[above] {$x_2$};
\draw[densely dashed] (.75,1.25)--(1.25,.75);
\draw[line width=2.5pt] (-.30,2.30)--(.75,1.25) (1.25,.75)--(2.20,-.20);
\node at (1.85,2.16) {$K+\Om$};
\node at (.70,.34) {$T<2$};
\node at (.72,1.81) {$K$};
\draw[->] (.72,1.68)--(.61,1.435);
\node at (1.92,.78) {$K$};
\draw[->] (1.82,.68)--(1.60,.44);
\draw[fiber,->] (.4,0)--(.4,2.58);
\draw[fiber] (1,0)--(1,1);
\draw[fiber,->] (1,1.25)--(1,2.58);
\node[point] at (.4,0) {};
\node[point] at (1,0) {};
\node[cut] at (1,1) {};
\node[point] at (1,1.25) {};
\node[below] at (.4,-.02) {$0.4$};
\node[below] at (1,-.02) {$1$};
\node[left] at (-.14,2) {$2$};
\node[above] at (2,.02) {$2$};
\begin{scope}[xshift=7.8cm]
 \draw[fiber,->] (0,0)--(0,2.58);
 \node[point] at (0,0) {};
 \node[left] at (0,0) {$0$};
 \node[below] at (0,-.21) {$x_1=0.4$};
 \draw[guide] (-.13,1.6)--(.13,1.6);
 \node[right] at (.13,1.6) {$b=c$};
 \node[above] at (0,2.58) {$x_2$};
\end{scope}
\begin{scope}[xshift=11.55cm]
 \draw[fiber] (0,0)--(0,1);
 \draw[fiber,->] (0,1.25)--(0,2.58);
 \node[point] at (0,0) {};
 \node[left] at (0,0) {$0$};
 \node[cut] at (0,1) {};
 \node[point] at (0,1.25) {};
 \node[left] at (-.05,1) {$c$};
 \node[left] at (-.05,1.25) {$b$};
 \draw[->] (.48,1.125) node[right] {gap} --(.03,1.125);
 \node[below] at (0,-.21) {$x_1=1$};
 \node[above] at (0,2.58) {$x_2$};
\end{scope}
\end{tikzpicture}
\caption{The set in \eqref{eq:splice} for $n=2$, clipped to the window.
The heavy segments of $K$ on $T=2$ project onto $[-0.30,0.75]\cup[1.25,2.20]$.
Their total length equals that of $\Delta$.
At $x_1=0.4$ the two parts join at $b=c=1.6$.
At $x_1=1$ the section is $[0,c)\cup[b,\infty)$ with $c=1$ and $b=1.25$.}
\label{fig:splice}
\end{figure}

Put $F(s)=\nu(sA)$ and $g(s)=\log F(s)$ for $s>0$.
Extend $f$ by $f(v)=1$ for $v>1$ to account for the lower sections.
If $R$ has gamma density $r^{n-1}e^{-r}/(n-1)!$ on $r>0$, disintegration gives
\begin{equation}\label{eq:gamma}
 F(s)=\E f(sn/R).
\end{equation}
In fact, on the hyperplane $T=r$ the change of variables $x\mapsto nx/r$ sends the section of $sA$ to $\Delta$ for $r<sn$, and to $(sn/r)K+(1-sn/r)\Delta$ otherwise.
In the first $n-1$ coordinates, the orthant section at height $r>0$ has volume $r^{n-1}/(n-1)!$.
Euclidean area on this plane has an extra factor $\sqrt n$, canceled in coarea by $|\nabla T|=\sqrt n$.
Thus the gamma density is multiplied by the relative section volume $f(sn/r)$.
This calculation allows negative individual coordinates.

We choose $s$ strictly between $\log 2$ and $1$.
The first margin makes $2e^{-s}<1$ in the estimate at large heights.
The second keeps $se^{1-s}$ below one by a fixed amount in the gap estimate.
The interval below also ensures $1/2<sn/r<1$ when $0.9n\le r\le1.1n$.

\begin{lemma}\label{lem:height}
For $0.76\le s\le0.82$ we have
\[
 0\le g(s)\le C\bigl(\eps+e^{-cn}\alpha\bigr).
\]
For some $s$ in the interior of this interval we also have
\begin{equation}\label{eq:deriv}
 g(s)-sg'(s)\le C\bigl(\eps+e^{-cn}\alpha\bigr).
\end{equation}
\end{lemma}
\begin{proof}
The lower bound follows from $f\ge1$.
For $R\le2sn$ the excess is at most $e^{2\eps}-1$ by \eqref{eq:good} and the extension of $f$.
For the remaining heights Lemma~\ref{lem:exterior} bounds the contribution to $F(s)-1$ by
\begin{align*}
 (\alpha+e^\eps-1)\int_{2sn}^\infty
 \left[2\left(1-\frac{sn}r\right)\right]^d \frac{r^d e^{-r}}{d!}\,dr
 &= (\alpha+e^\eps-1)2^d e^{-sn}\Prb(R>sn).
\end{align*}
Here $d=n-1$, and the shift by $sn$ cancels the power of $r$.
Since $0.76>\log 2$, the factor $2^de^{-sn}$ is exponentially small.
The derivative bound follows by the mean value theorem on this fixed interval, using differentiability as in \eqref{eq:dilate}.
\end{proof}

\subsection{The cost of the gaps}
Fix $s\in(0.76,0.82)$ as in \eqref{eq:deriv} and let $X$ have law $\nu(\,\cdot\mid sA)$.
On each coordinate line the upper part $sK+\Om$ cuts out a ray or the empty set.
Given $X_{-i}=y$, put
\[
 c=sn-\sum_{j\ne i} y_j.
\]
There is a lower interval precisely when $y\ge0$ coordinatewise and $c>0$.
In that case the section has the form $[0,c)\cup[b,\infty)$ with $b\ge c$, where $b=\infty$ is allowed.
If $b=c$ this is a ray.
If $b>c$, the point formed by inserting $c$ in $y$ belongs to $s\Delta\setminus sK$.
Indeed, membership in $sK$ would start the upper ray at $c$.

For almost every $y$ under the law of $X_{-i}$, the section has positive finite exponential mass.
Write $F_i(y)$ for the corresponding conditional law of $X_i$, and $h_i(y)$ for its differential entropy.
We compare $F_i(y)$ with a translated unit exponential $Q_i(y)$ and put $e_i(y)=\TV(F_i(y),Q_i(y))$.
For a ray use the conditional law itself, with approximation error $e_i(y)=0$.
For a section with a gap let
\[
 Z=1-e^{-c}+e^{-b}
\]
and let $Q_i(y)$ be the normalized restriction of $e^{-x}\,dx$ to $[-\log Z,\infty)$.
The two unnormalized restrictions have the same mass $Z$.
Both are contained in the positive half-line and omit mass at most $e^{-c}$ from it.
Consequently
\begin{equation}\label{eq:gap}
 Ze_i(y)\le e^{-c},\qquad
 Z(1-h_i(y))=-Z\log Z+ce^{-c}-be^{-b}\le(1+c)e^{-c}.
\end{equation}
For the identity integrate $xe^{-x}$ over the two intervals.
We use $be^{-b}=0$ at infinity and $-Z\log Z\le1-Z$.

The marginal density of $y$ on such sections is $Ze^{-\sum_{j\ne i}y_j}/F(s)$.
After multiplication by \eqref{eq:gap} the exponential factor is exactly $e^{-sn}$.
Every $y$ producing a gap is in the projection of $s\Delta\setminus sK$ obtained by deleting coordinate $i$.
Deletion of the $i$th coordinate is an affine bijection on the height plane, with constant Jacobian. It takes $s\Delta$ to the ordinary simplex of volume $(sn)^{n-1}/(n-1)!$, and takes its missing part to the same fraction $\alpha$ of that volume.
Hence
\begin{equation}\label{eq:toll}
 \sum_i \E\bigl[e_i(X_{-i})+(1-h_i(X_{-i}))_+\bigr]
 \le\frac{n(2+sn)e^{-sn}(sn)^{n-1}}{(n-1)!\,F(s)}\,\alpha
 \le C e^{-c_1 n}\alpha .
\end{equation}
The last inequality follows from Stirling's formula, since $s e^{1-s}\le0.82e^{0.18}<1$ and $F(s)\ge1$.
Here the choice $s<1$ is essential.

\subsection{Returning to one height}
By \eqref{eq:entropy}, \eqref{eq:dilate}, \eqref{eq:deriv} and \eqref{eq:toll},
\[
 \dt(X)=g(s)-sg'(s)+\sum_i \E(1-h_i(X_{-i}))
 \le C\eta,\qquad
 \eta=\eps+e^{-c_2n}\alpha
\]
for an absolute $c_2>0$.
Theorem~\ref{thm:product} bounds the expected distance to the product of the sections through $X$.
Replacing their conditional laws by $Q_i(X_{-i})$ costs at most the sum of the individual distances, by changing one factor at a time.
The expectation of this sum is controlled by \eqref{eq:toll}, because the sections all pass through a point sampled with the original law.
Choose one point for which the combined cost is at most $C\eta$.
Its product of rays is a translated orthant $b+\Om$.
By \eqref{eq:mass} and Lemma~\ref{lem:height}, for $\eta$ sufficiently small,
\begin{equation}\label{eq:recover}
 \nu(sA\dif(b+\Om))\le C\eta,\qquad |T(b)|\le C\eta .
\end{equation}

Restrict \eqref{eq:recover} to heights in $[0.9n,1.1n]$.
For large $n$ their gamma probability exceeds $1/2$ by Chebyshev's inequality.
The sections of $b+\Om$ rescale to $S_{nb/r}$ in $H$.
The disintegration used in \eqref{eq:gamma} gives
\[
 \int_{0.9n}^{1.1n}
 \left|\left(\tfrac{sn}r K+(1-\tfrac{sn}r)\Delta\right)
                  \dif S_{nb/r}\right|
 \frac{r^{n-1}e^{-r}}{(n-1)!}\,dr \le C\eta.
\]
Only an inequality is needed, since the translated orthant can extend even to negative heights.
For some $r$ in this interval the symmetric difference is at most $C\eta$.
Put $u=sn/r$. Then $1/2<u<1$ and $nb/r=u(b/s)$.
Apply Lemma~\ref{lem:match} with threshold $b/s$, whose coordinate sum has absolute value at most $C\eta$.
We obtain
\[
 2\alpha\le C\eps+C e^{-c_2n}\alpha .
\]
Choosing a fixed $n_0$ large enough, we can absorb the last term for all $n\ge n_0$.
This proves \eqref{eq:main} in large dimensions.

\section{Fixed dimensions and measurable sets}\label{sec:fixed}

The preceding argument needs a factor smaller than one in the last absorption.
For each fixed dimension we can obtain such a factor directly by comparing sections parallel to a facet.
This argument loses uniformity in the dimension.

\subsection{Qualitative containment}
Let $d\ge2$ be fixed and $K$ compact.
In this section only, use barycentric coordinates of sum \emph{one}, with $\Delta$ again the nonnegative simplex and normalized $d$-volume $|\Delta|=1$.
Write $\eps=L(1/2)$ as before.
Put
\[
 c_i=\min_{x\in K}x_i,\qquad \lambda=1-\sum_i c_i,\qquad
 P=c+\lambda\Delta .
\]
Thus $K\subset P$, $\lambda\ge1$, and $K$ meets every facet of $P$.

\begin{lemma}\label{lem:compact}
For every fixed $d\ge2$ and every $\eta>0$ there exists $\eps_0(d,\eta)>0$ such that every compact $K$ of volume one with $L(1/2)<\eps_0(d,\eta)$ satisfies $\lambda<1+\eta$.
\end{lemma}
\begin{proof}
Let $D$ be the diameter of $\Delta$ and choose a maximal collection of points of $K$ at pairwise distances greater than $D$.
There are at most $2^d e^\eps$ such points, since their translates of $\Delta$ are disjoint subsets of $K+\Delta$.
The closed balls of radius $D$ about them cover $K$.
Join centers at distance at most $3D$.
If this graph is disconnected, $K$ splits into two nonempty compact sets at distance greater than $D$, so their sums with $\Delta$ are disjoint.
Writing their volumes as $a,1-a$ gives
\[
 2^de^\eps\ge(1+a^{1/d})^d+(1+(1-a)^{1/d})^d\ge2^d+1.
\]
For a null piece use one translate of $\Delta$.
The last inequality follows by expanding the powers.
Thus for small $\eps$ the graph is connected and the diameter of $K$ is bounded in terms of $d$.

For a sequence with $\eps_j\to0$, translate and pass to a Hausdorff convergent subsequence $K_j\to K_\infty$.
By containment in shrinking neighborhoods, $|K_\infty|\ge1$.
Each point of $K_\infty+\operatorname{relint}\Delta$ eventually belongs to $K_j+\Delta$.
The difference of $K_\infty+\Delta$ and this relatively open sum is null.
Indeed at each point of the difference the interior of a single translate of $\Delta$ has positive lower density, so the difference has no density point.
Fatou's lemma gives $|K_\infty+\Delta|\le2^d$.

Brunn--Minkowski and its equality case \cite[p.~363]{Gardner}, \cite[\S1]{FJ} now imply that $|K_\infty|=1$ and that $K_\infty$ agrees almost everywhere with a translate of $\Delta$.
It contains that translate by closedness.
An extra point would violate a facet inequality and add positive volume to the sum with $\Delta$.
Hence $K_\infty$ is exactly the translate.
The coordinate minima are continuous under Hausdorff convergence, and $\lambda$ is translation invariant.
The argument applies to every subsequence.
\end{proof}

\subsection{Loss on a facet section}
Write
\[
 \delta=|P\setminus K|=\lambda^d-1,\quad M=(P+\Delta)/2,\quad
 L=(K+\Delta)/2.
\]
By Lemma~\ref{lem:compact} we may take $\delta$ as small as needed in terms of $d$.
We will show that
\begin{equation}\label{eq:recoverfixed}
 |M\setminus L|\le(1-\sigma_d)\delta/2
\end{equation}
for some $\sigma_d>0$. Since $|M|=1+\delta/2+O_d(\delta^2)$, a strict improvement on $\delta/2$ will leave an excess linear in $\delta$.
The factor $1/2$ accounts for the change in thickness of a layer. The strict gain comes from the areas within the layer.

Partition $P$ according to the index minimizing $x_i-c_i$, ignoring ties.
Write $F_i=\{y\in\Delta:y_i=0\}$ and $m=d-1$.
The section of region $i$ at minimum $t$ and its counterpart in $M$ at minimum $t/2$ relative to $c/2$ are
\[
 P_i(t)=c+t\ind+aF_i,\qquad
 M_i(t/2)=c/2+(t/2)\ind+\tfrac{1+a}2F_i,\qquad
 a=\lambda-nt,
\]
where $\ind$ is the vector of ones.
For now $0\le t\le\tau$, where $\tau<1/(2n)$ is small.
Let $q$ be the fraction of $P_i(t)$ covered by $K$ in $m$-dimensional volume.
If $q>0$, take midpoints of $K\cap P_i(t)$ with $F_i$.
By Brunn--Minkowski in the facet direction, the fraction of $M_i(t/2)$ covered by $L$ is at least
\[
 h_a(q)=\left(\frac{1+a q^{1/m}}{1+a}\right)^m .
\]
Thus for $0<q<1$ the ratio of uncovered area in $M_i(t/2)$ to missing area in $P_i(t)$ is at most
\begin{equation}\label{eq:arearatio}
 \left(\frac{1+a}{2a}\right)^m\frac{1-h_a(q)}{1-q}.
\end{equation}
At $a=1$ this expression is strictly less than one, since $h_1(q)>q$.
The continuous extensions at $q=0$ and $q=1$ of the last fraction are
$1-(1+a)^{-m}$ and $a/(1+a)$, respectively.
Compactness therefore gives a uniform gap below one for $a$ close to one.
When $q=1$ there is no loss.

The case $q=0$ needs an additional argument, as the input section could be empty.
Choose $p\in K$ with $p_i=c_i$.
Then
\[
 \tfrac12\bigl(p+t\ind+(1-nt)F_i\bigr)
 \subset L\cap M_i(t/2).
\]
Indeed $t\ind+(1-nt)F_i\subset\Delta$, and $p-c$ is nonnegative with $i$th coordinate zero.
The covered fraction is at least $((1-nt)/(1+a))^m$.
The ratio of uncovered area to missing area is consequently bounded above by a function tending to $1-2^{-m}$ as $(t,\lambda)\to(0,1)$.
Choose $\tau$ and then the upper bound on $\delta$ so that all these ratios are bounded by $1-\sigma_d$.

It remains to cover the region of $M$ deeper than these layers.
For $z$ there, $w=2z-c$ has all coordinates at least $\tau$.
Put $y=w/(1+\lambda)$ and $x=c+\lambda y$.
Then $x+y=2z$ and each coordinate of $y$ and of $x-c$ is at least $\tau/3$ for $\lambda\le2$.
The intersection $P\cap(2z-\Delta)$ contains a relative ball of radius $\tau/4$ about $x$.
For sufficiently small $\delta$ its volume exceeds $|P\setminus K|$, so $z\in L$.

Integrate over the regions indexed by $i$.
On the sum-one plane the tangential gradient of $x_i$ is $e_i-\ind/n$, of norm $\sqrt{1-1/n}$.
The coarea factors are thus the same for both sections, including the common volume normalization, and $dt$ in $P$ corresponds to $dt/2$ in $M$.
This proves \eqref{eq:recoverfixed}.
It follows that
\[
 e^\eps=|L|\ge\left(\frac{1+\lambda}{2}\right)^d
                -(1-\sigma_d)\delta/2
 \ge1+\sigma_d\delta/4
\]
for sufficiently small $\delta$, by expansion at $\delta=0$.
Since $P$ contains a translate of $\Delta$, we have $\A(K,\Delta)\le2\delta$.
This proves \eqref{eq:main} with a constant depending on $d$.
For deficits bounded away from zero in that dimension use $\A\le2$.

\subsection{The line and exhaustion}
For a compact set of length one, adding a unit interval gives length two plus the sum of the lengths of the internal gaps, each truncated at one.
Indeed each gap of length $\ell$ leaves a gap of length $(\ell-1)_+$ in the enlarged interval hull.
When $2(e^\eps-1)<1$ none of the gaps is truncated.
The interval hull then has length $1+2(e^\eps-1)$, which gives the desired estimate by placing a unit interval inside it.

We can now take the maximum of the finitely many constants for $n<n_0$ and the absolute constant in Section~\ref{sec:lift}.
For measurable $K$ choose compact subsets $K_j$ of positive volumes tending to $|K|$, and homothetic simplices $\Delta_j\subset\Delta$ with $|\Delta_j|=|K_j|$.
For the pair $K_j,\Delta_j$ the deficit is at most
\[
 \eps+\log(|K|/|K_j|).
\]
Enlarging a translate of $\Delta_j$ to the corresponding translate of $\Delta$ costs $|\Delta|-|\Delta_j|$ in symmetric difference.
The change from $K_j$ to $K$ costs the same.
Taking the limit proves Theorem~\ref{thm:main} without requiring convergence of the sumsets.

\section{Interpolation and sharpness}\label{sec:examples}

\begin{corollary}\label{cor:interp}
For the sets of Theorem~\ref{thm:main} and $0<t\le1/2$ we have
\[
 \A(K,\Delta)\le \frac{C}{2t}L(t).
\]
If $K$ is convex, then for all $0<t<1$,
\[
 \A(K,\Delta)\le\frac{C}{2\min(t,1-t)}L(t).
\]
\end{corollary}
\begin{proof}
For compact $K$ and $t\le1/2$, write
\[
 tK+(1-t)\Delta=2t\left(\frac{K+\Delta}{2}\right)+(1-2t)\Delta .
\]
Multiplicative Brunn--Minkowski gives $L(t)\ge2tL(1/2)$.
Use Theorem~\ref{thm:main} and the compact approximation of Section~\ref{sec:fixed} to obtain the estimate for measurable $K$.
For convex $K$ the analogous identity with $K$ in place of $\Delta$ at the endpoint gives the other half. One may exhaust a nonclosed convex set from within by compact convex subsets in this argument.
\end{proof}

For a convex body $K$ denote by $V(K[d-1],\Delta)$ the mixed volume with $d-1$ copies of $K$ and one of $\Delta$.
The coefficient of $s$ in $|K+s\Delta|$ is $dV(K[d-1],\Delta)$ in the convention of \cite[\S5, (14)--(15)]{Gardner}.
\begin{corollary}
If $K$ is a convex body of the same volume as $\Delta$, then
\[
 \A(K,\Delta)\le C d\left(\frac{V(K[d-1],\Delta)}{|K|}-1\right).
\]
\end{corollary}
\begin{proof}
For $0<s<1$ use Corollary~\ref{cor:interp} at $t=1/(1+s)$ to obtain
\[
 \frac{2}{1+s}\A(K,\Delta)
 \le \frac{C}{s}\log\frac{|K+s\Delta|}{(1+s)^d|K|}.
\]
As $s\downarrow0$ the right side tends to
$Cd(V(K[d-1],\Delta)/|K|-1)$.
\end{proof}

\subsection{An exact shear calculation}
Let $\Delta=\conv\{(0,0),(1,0),(0,1)\}$ and let $K_s$ be its image under $(x,y)\mapsto(x+sy,y)$ for $0<s<1$.
The sum $K_s+\Delta$ is the pentagon with successive vertices
\[
 (0,0),\ (2,0),\ (1+s,1),\ (s,2),\ (0,1).
\]
Its area is $2+s$, so $L(1/2)=\log(1+s/2)$.
To find the optimal translation, consider the overlap $J(a,b)$ of $K_s$ with $(a,b)+\Delta$, in ordinary area.
At height $y\in[0,1]$ the first triangle occupies $[sy,1-y+sy]$.
If $b<0$, increasing $b$ to zero only enlarges the intersection.
If $b\ge0$, replacing a negative $a$ by zero cannot decrease the overlap.
Thus it suffices to consider $a\ge0$ and $0\le b\le1$, for which
\[
 J(a,b)=\int_b^1 [1-y-(a-sy)_+-(sy-a-b)_+]_+\,dy .
\]
This is Lipschitz in $b$.
For almost every $b$,
\[
 \partial_b J\le -[1-b-(a-sb)_+]_+ +[1-(a+b)/s]_+\le0 .
\]
Indeed, an increase of the integrand can occur only when $sy>a+b$.
For the last inequality use $(a+b)/s\ge b+(a-sb)_+$.
Thus $b=0$ is optimal.
Reducing $a>s$ to $s$ can only help.
For $0\le a\le s$ split the integral at $a/s$ and $(1+a)/(1+s)$ to obtain
\[
 1-2J(a,0)=2\int_0^1\min(1-y,|a-sy|)\,dy
 =\frac{a^2}{s}+\frac{(s-a)^2}{s(1+s)} .
\]
The minimum occurs at $a=s/(2+s)$, giving
\[
 \A(K_s,\Delta)=\frac{2s}{2+s}=2(1-e^{-L(1/2)}).
\]
Thus the constant in Theorem~\ref{thm:main} must be at least two even for convex sets in the plane.

\subsection{Two intervals}
The measurable case forces a larger lower bound. Take $\Delta=[0,1]$ and
\[
 K=[0,1/2]\cup[1/2+g,1+g],\qquad 0<g<1/2.
\]
A unit interval meeting both components contains the entire gap, so its overlap with $K$ is at most $1-g$.
One meeting just one component has overlap at most $1/2$, and $\Delta$ attains $1-g$.
Since $K+\Delta=[0,2+g]$,
\[
 \frac{\A(K,\Delta)}{L(1/2)}=\frac{2g}{\log(1+g/2)}
 \longrightarrow 4\qquad(g\downarrow0).
\]
In particular a universal constant must be at least four.

\subsection{Cutting off the corner of an orthant}
The order in Theorem~\ref{thm:weight} is sharp as well.
In two dimensions set $A_t=\{x,y\ge0:x+y\ge t\}$ for $t>0$, and let
$p=\nu(A_t)=(1+t)e^{-t}$.
Choose $a$ with $T(a)=\log p$. Then $B=A_t+a$ has mass one and
\[
 \log\nu((B+\Om)/2)=\log(1+t/2)-\tfrac12\log(1+t)
   \sim t^2/8\qquad(t\downarrow0).
\]
Translate back by $-a$.
Any comparison orthant of original mass one now has thresholds of sum
$\ell=-\log p\sim t^2/2$.
One threshold is at least $\ell/2$.
The region with that coordinate in $[0,\ell/2)$ and the other at least $t$ lies in $A_t$ and outside this orthant.
It contributes $(1-e^{-\ell/2})e^{-t}/p$ to the original difference, of order $t^2$.

\section{Concluding remarks}\label{sec:end}

The two halves of Corollary~\ref{cor:interp} use convexity of different summands.
For convex $K$ the corollary already gives both halves in every dimension.
For general measurable $K$ the question is whether the bound for $1/2<t<1$ holds with a constant independent of the dimension.
It has an equivalent formulation in terms of first variation.
Take $|\Delta|=1$ and translate $\Delta$ to contain the origin in its interior.
For compact $E$ of volume one define its lower outer Minkowski content relative to $\Delta$ by
\[
 M_\Delta(E)=\liminf_{h\downarrow0}\frac{|E+h\Delta|-1}{h}.
\]

\begin{question}\label{q:content}
Is there an absolute constant $C$ such that
\[
 \A(E,\Delta)\le C\bigl(M_\Delta(E)-d\bigr)
\]
for every $d\ge1$, compact $E\subset\R^d$ and simplex $\Delta\subset\R^d$ with $|E|=|\Delta|=1$?
\end{question}

For fixed $d$ a constant $C_d$ follows from known perimeter estimates.
For $d=1$ finite content forces a compact set of length one to have only finitely many internal gaps, by the gap formula of Section~\ref{sec:fixed} with enlargement length $h$.
Each gap contributes one to $M_\Delta(E)-1$, so the claim follows from $\A\le2$ unless $E$ is already an interval.
For $d\ge2$ a volume-preserving affine change fixes a reference simplex in each dimension, since translations do not change either quantity.
Let $P_\Delta(E)$ denote the anisotropic perimeter, the supremum of $\int_E\operatorname{div}X$ over compactly supported smooth vector fields taking values in $\Delta$.
Then
\[
 P_\Delta(E)\le M_\Delta(E).
\]
Indeed for each such $X$ the map $x\mapsto x+hX(x)$ is injective for $h\|DX\|_\infty<1$ and sends $E$ into $E+h\Delta$.
Integrating its Jacobian $1+h\operatorname{div}X+O_X(h^2)$ and taking the lower limit proves the assertion.
Finite content therefore implies finite perimeter, since $\Delta$ contains a ball about zero.

As $P_\Delta(E)-d$ tends to zero, the quantitative Wulff inequality \cite[Theorem 1.1]{FMP} gives closeness in measure to a translate of $\Delta$.
After translation we may apply the local estimate of Figalli and Zhang \cite[Theorem~1.4 and the definition following (1.4)]{FZ} at equal volume.
It bounds the symmetric difference from a nearby polytope with the same outward unit facet normals by a constant times the perimeter excess over that polytope.
The polytope is a translate of $\Delta$. Indeed translation matches $d$ independent supports and the remaining support is fixed by volume.
Its anisotropic perimeter is $d$, giving the claimed estimate for small deficit.
For the remaining deficits use $\A\le2$.

An affirmative answer would give
\begin{equation}\label{eq:endpoint}
 \A(K,\Delta)\le C'\frac{L(t)}{1-t},\qquad 1/2<t<1,
\end{equation}
for every measurable $K$ of volume one, with $C'$ absolute.
Conversely, \eqref{eq:endpoint} implies the proposed bound by setting $t=1/(1+h)$ and taking the lower limit.
Here $|E+h\Delta|\to1$ by continuity from above.

For the forward implication we use an intermediate enlargement, as in the concentration arguments of \cite{BJ,Cube,Ball}.
Take compact $K$, set $R=(1-t)/t$ and write
\[
 a(r)=|K+r\Delta|^{1/d},\qquad q(r)=a(r)-1-r .
\]
Brunn--Minkowski makes $q$ nondecreasing, with $q(0)=0$.
Suppose $L(t)\le1$, since otherwise \eqref{eq:endpoint} is trivial.
Then $q(R)=(1+R)(e^{L(t)/d}-1)\le C L(t)/d$.
Since $\int_0^R q'(r)\,dr\le q(R)-q(0)$ by monotonicity, there is a differentiability point $r\in(0,R)$ with $q'(r)\le 2q(R)/R$.
For $E=(K+r\Delta)/a(r)$ we have
\[
 |E+h\Delta|=\left(\frac{a(r+ha(r))}{a(r)}\right)^d,\qquad
 M_\Delta(E)-d=d q'(r).
\]
Apply the proposed estimate to $E$.
The set $J=(K+r\Delta)/(1+r)$ is $\lambda E$ with
$1\le\lambda=a(r)/(1+r)\le1+q(R)$, whence $\lambda^d-1\le C L(t)$.
By nesting $\Delta\subset\lambda\Delta$ we get
\[
 \inf_z |J\dif(z+\Delta)|
 \le\lambda^d\A(E,\Delta)+\lambda^d-1
 \le C L(t)/R.
\]
In the coordinates of Lemma~\ref{lem:match}, $J=uK+(1-u)\Delta$ for $u=1/(1+r)>1/2$.
A translate of $\Delta$ in $H$ is $S_z$ with $T(z)=0$.
Apply the lemma with $b=z/u$ and take the infimum over $z$.
Since $1/R=t/(1-t)$, this gives \eqref{eq:endpoint} for compact $K$, and exhaustion gives the measurable case.

The midpoint deficit need not tend to zero with the content deficit, even in a fixed dimension.
In dimension two take two widely separated translates of $\sqrt{1-\eta}\,\Delta$ and $\sqrt\eta\,\Delta$.
For their union $K$, the two enlargements stay disjoint up to radius one, so
\[
 M_\Delta(K)-2=2(\sqrt{1-\eta}+\sqrt\eta-1)\longrightarrow0,\qquad
 L(1/2)\longrightarrow\log(5/4).
\]
The smaller component retains the full contribution of a half-sized simplex at the midpoint even as its own area tends to zero.

\section*{AI statement}
GPT-6, Claude Opus~5.5, Gemini Carbon and Gemini Neon assisted with the proofs, exposition and review.
The author takes full responsibility for all mathematical results and the contents of this manuscript.

\end{document}